\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,needspace}
\usepackage[
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{
  pdftitle={Local Limits Do Not Determine Normalized Adjacency Rank over F2},
  pdfauthor={Yuichi Yoshida}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Unif}{\operatorname{Unif}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\adj}{\operatorname{Adj}}

\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}

\title{Local Graph Limits Do Not Determine Normalized Adjacency Rank over $\F$}
\author{Yuichi Yoshida\\
  National Institute of Informatics\\
  \texttt{yyoshida@nii.ac.jp}}
\date{Research draft}

\begin{document}
\maketitle

\begin{abstract}
We construct two sequences of finite simple bipartite graphs of maximum
degree three with the same Benjamini--Schramm limit and different limiting
normalized adjacency ranks over $\mathbb F_2$. This disproves the
finite-field rank convergence conjecture of Ab\'ert and Szegedy in
characteristic two. On these graph sequences, a fixed radius-one XOR rule
applied to independent uniform vertex bits has different limiting output
entropies per vertex. We also give two sequences of bounded-degree
two-dimensional simplicial complexes with the same local limit and different
limiting second Betti numbers per vertex over $\F$.

For some absolute $\varepsilon>0$, estimating the rank over $\F$ of an
$N\times N$ binary matrix to within $\varepsilon N$ requires
$\Omega(N)$ row or column queries, even with at most three ones per row and
column. For a bounded-degree two-dimensional complex on $M$ vertices,
estimating the second Betti number over $\F$ to within $\varepsilon M$ requires
$\Omega(M)$ queries, each of which returns all simplices containing a
specified vertex. Both bounds hold for randomized adaptive algorithms that
succeed with probability at least $2/3$ on every input.
\end{abstract}

\section{Introduction and main results}
\label{sec:intro}

A local limit records, for each radius, the limiting distribution of
the neighborhood of a uniformly chosen vertex. Which global quantities
have limits determined by this information? One example for bounded-degree
graphs is the normalized rank of the adjacency matrix over $\mathbb R$.
The empirical spectral measure puts
equal mass on each eigenvalue, counted with multiplicity, so its mass at
zero is one minus the normalized rank. Under local convergence, this
mass converges \cite[Theorem~4]{ATV}. Ab\'ert asked whether normalized
adjacency rank converges over finite fields \cite[Question~12]{Abert10}.
M\'esz\'aros records this as a conjecture of Ab\'ert and Szegedy
\cite[Introduction, after Theorem~1.9]{Meszaros20}.

We answer the question in characteristic two. Even for simple bipartite
graphs of maximum degree three, two sequences can have the same local
limit while their normalized adjacency ranks over $\F$ approach different
values.

\paragraph{Local convergence.}
For a finite graph $G$, let $\nu_R(G)$ be the distribution of the
unlabelled rooted radius-$R$ neighborhood of a uniformly chosen vertex.
A sequence with $|V(G_j)|\to\infty$ is Benjamini--Schramm convergent if
$\nu_R(G_j)$ converges for every fixed $R$. Its limit is a probability
distribution on rooted graphs, specified by these neighborhood distributions.
All graph sequences below have a common degree bound; disconnected
graphs are allowed. For a field $\mathbb K$, write
\[
 r_{\mathbb K}(G)=
 \frac{\rank_{\mathbb K}\adj(G)}{|V(G)|}.
\]
Unless stated otherwise, matrix ranks in the proofs are over $\F$.

\Needspace{12\baselineskip}
\begin{theorem}[Failure of normalized rank convergence]
\label{thm:local-rank}
There are two sequences $G_j^0,G_j^1$ of finite simple bipartite graphs
of maximum degree three, a common Benjamini--Schramm limit $\mu$, and
constants $a_0<a_1$ such that
\[
 G_j^0\longrightarrow\mu,\qquad
 G_j^1\longrightarrow\mu,\qquad
 r_{\F}(G_j^i)\longrightarrow a_i
 \quad(i=0,1).
\]
We may take $|V(G_j^0)|=|V(G_j^1)|$ for every $j$. Consequently, there is a
Benjamini--Schramm convergent graph sequence whose normalized adjacency
rank over $\F$ does not converge. The same conclusions hold over every
field of characteristic two.
\end{theorem}

This disproves the Ab\'ert--Szegedy conjecture in characteristic two,
already for unweighted simple graphs. In fact, the same local limit can
occur with any limiting normalized rank in a nondegenerate interval;
see \cref{cor:interval}.

\subsection{How the construction works}

View a square binary matrix $A$ as a bipartite graph with one vertex per
row, one per column, and an edge for each nonzero entry. If $A$ has
dimension $N$, its graph has $2N$ vertices and adjacency rank $2\rank A$,
so its normalized rank is $\rank A/N$. A query for the neighbors of a
vertex reads one row or column of $A$. Exploring a ball of radius $R$
thus takes a number of queries that depends only on $R$ and the degree
bound.
We seek two distributions on sparse matrices such that exploring a ball
of any fixed radius gives the same distribution of queries and answers
in both cases once the matrices are sufficiently large.
At the same time, the rank of every matrix drawn from the second distribution
should exceed that of every matrix drawn from the first by a positive
fraction of the matrix dimension.

To see how information can be hidden from coordinate queries, consider
a uniformly random binary vector of even parity and one of odd parity.
The two distributions agree on every proper subset of the $n$
coordinates. Simply putting these bits on the diagonal of a matrix
would give little control over rank. Flipping one bit changes parity
and changes the rank by just one. We seek two cosets with the same
projections onto small sets of coordinates. We will associate a sparse
matrix with each vector so that its rank differs by order $n$ depending
on which coset contains the vector.
We use the construction of
Li, Li, Han, and Liu \cite{LLHL26} for both purposes.
Its distance bound gives subspaces $B\subseteq Z_3\subseteq\F^n$ with
the following property. For any shift $b_*\in Z_3$, a uniform vector in
$B$ and a uniform vector in $b_*+B$ have the same distribution on every
set of fewer than $\delta n$ coordinates, for a constant $\delta>0$.
Fix the random choices of an adaptive algorithm. Each possible transcript
(the sequence of queries and answers) occurs precisely when the queried
coordinates take the specified values. An algorithm that reads fewer
than $\delta n$ coordinates therefore has the same transcript distribution
when the vector is sampled from either coset.

The same construction gives sparse matrices $H_1,H_2$ with kernels
$Z_1,Z_2$ and a sparse trilinear form $T(x,y,b)$. On $Z_1\times Z_2$, the form
$T(\cdot,\cdot,b)$ vanishes for every $b\in B$. There are vectors
$u_i\in Z_1$, $v_i\in Z_2$, and $z_i\in Z_3$ for $1\le i\le m$,
where $m\ge\rho n$ for a constant $\rho>0$, such that
$T(u_i,v_j,z_k)$ equals one exactly when $i=j=k$. Choose
$b_*=\sum_{k=1}^m z_k$. Then
\[
 \bigl(T(u_i,v_j,b_*)\bigr)_{i,j=1}^m=I_m .
\]
Adding an element of $B$ to $b_*$ leaves the restricted form unchanged,
so it has rank at least $m$ throughout $b_*+B$ and rank zero throughout
$B$.

The restriction may have a dense matrix in bases of $Z_1,Z_2$. Write
$T(x,y,b)=x^{\mathsf T}D_by$. In each $H_a$, retain a maximal linearly
independent set of its rows. We encode the restriction with the sparse
block matrix
\[
 M_b=\begin{pmatrix}H_2&0\\D_b&H_1^{\mathsf T}\end{pmatrix}.
\]
In $M_b(y,z)=0$, the first block row requires $y\in Z_2$. The second
requires $D_by\in\im H_1^{\mathsf T}=Z_1^\perp$, which says precisely
that $T(x,y,b)=0$ for every $x\in Z_1$. For each such $y$, the vector
$z$ is unique. It follows that $\rank M_b$ equals the rank of the
restriction plus $\rank H_1+\rank H_2$. Each row or column of $M_b$ can
be read using only a constant number of coordinates of $b$.

To reach degree three, we give each occurrence of a variable its own
copy, equate successive copies, and split long equations into equations
for partial sums. We allocate the copies for every position that could
be nonzero, so the row and column labels are the same for every $b$.
Each original solution extends uniquely to the new variables, so the
nullity is preserved. Since the number of added columns is independent
of $b$, the difference in ranks is preserved as well.
Padding with zeros gives square matrices $A_b$ of dimension $\Theta(n)$.
A row or column still depends on only a constant number of bits of $b$.

Finally, for each coset take the disjoint union of the graphs of $A_b$
over all $b$ in that coset. All summands have the same order, so choosing
a uniform root samples a uniform $b$ from the coset and then a uniform
vertex of its graph. For any fixed radius and all sufficiently large $n$,
exploring the ball reads fewer than $\delta n$ coordinates of $b$. The
two unions therefore have exactly the same rooted ball distribution at
that radius. Their normalized ranks are the averages over their
respective summands, so the rank gap persists. Passing to a subsequence
gives the two limits in \cref{thm:local-rank}.

\subsection{Output entropy of the XOR rule}

Put independent uniform bits $X_v$ on the vertices and apply the same
rule on every graph:
\begin{equation}
\label{eq:xor-rule}
 Y_v=\bigoplus_{u\sim v}X_u.
\end{equation}
The empty XOR is zero, and the rule has radius one. Color each vertex
by the pair $(X_v,Y_v)$. The distribution of rooted colored neighborhoods averages
over both the independent input bits and an independently chosen uniform
root; the underlying graph is deterministic. Convergence of these distributions
means convergence at every fixed radius. Write $H(Y)$ for the joint
Shannon entropy, in bits, of the entire output vector.

\begin{corollary}
\label[corollary]{cor:entropy}
For the graph sequences in \cref{thm:local-rank}, the distributions of
rooted neighborhoods in the colored graphs $(G_j^i,X,Y)$ have the same limit,
but their output entropies per vertex satisfy
\[
 \frac{H(Y\text{ on }G_j^i)}{|V(G_j^i)|}
 \longrightarrow a_i
 \quad(i=0,1).
\]
Thus normalized output entropy need not converge along a locally
convergent sequence, even for the single rule \cref{eq:xor-rule}.
\end{corollary}

Ab\'ert and Szegedy conjectured that, for a fixed finite automaton applied
to an i.i.d.\ vertex coloring, the output entropy per vertex converges
along every Benjamini--Schramm convergent graph sequence \cite{Abert18}.
The XOR rule gives a counterexample because
$H(\adj(G)X)=\rank_{\F}\adj(G)$. Indeed, $\adj(G)X$ is uniform on the
image of the adjacency matrix, which has $2^{\rank_{\F}\adj(G)}$ elements.

\subsection{Second Betti numbers}

The same matrices yield a topological example. In \cref{sec:topology}
we encode solutions of $A^{\mathsf T}x=0$ by sets of triangles with
zero boundary. A
two-dimensional simplicial complex $K$ consists of vertices, edges, and
triangles, with all faces included. Over $\F$, its boundary matrix
$\partial_2$ has one row per edge and one column per triangle, with an
entry equal to one when the edge belongs to the triangle. Since there
are no three-dimensional simplices, its second Betti number is
$\beta_2(K;\F)=\dim\ker\partial_2$. Equivalently, this is the dimension
of the space of triangle sets in which every edge occurs an even number
of times. For a simplicial complex, degree means degree in its $1$-skeleton,
the graph formed by its vertices and edges.
A rooted radius-$R$ neighborhood is the induced subcomplex on the
radius-$R$ vertex ball. Local convergence is defined by these rooted
neighborhood distributions.

\begin{theorem}
\label{thm:betti}
There are an absolute degree bound $d$ and two sequences of finite
two-dimensional simplicial complexes $K_j^0,K_j^1$ of maximum vertex
degree at most $d$ with the same local limit, but
\[
 \frac{\beta_2(K_j^i;\F)}{|V(K_j^i)|}\longrightarrow b_i,
 \qquad b_0\ne b_1.
\]
In particular, the normalized second Betti number over $\F$ need not
converge under local convergence. The same examples work over every field of
characteristic two.
\end{theorem}

Elek proved that normalized Betti numbers with real coefficients
converge under local convergence and can be estimated to any fixed
additive accuracy using a number of queries independent of the size
of the complex \cite{Elek09}. His result does not cover mod-$p$
coefficients. Our examples show that the corresponding conclusions
fail in characteristic two.

\subsection{Query lower bounds}

The two matrix distributions also give a linear lower bound on the number
of row or column queries needed to estimate rank. We transfer this bound
to second Betti numbers by answering each vertex query with at most four
matrix queries.
For a matrix, row and column weights mean the numbers of nonzero entries
in the corresponding row and column. The algorithm knows the dimension
and the bounds on these weights; a query specifies a row or column label and returns
all nonzero entries with their indices. For a simplicial complex, the
vertex set and degree bound are known. A \emph{star query} at a vertex
returns all simplices containing it, with their vertex labels. Computation is
free, and later queries may depend on earlier answers.

\Needspace{12\baselineskip}
\begin{theorem}[Linear query lower bounds]
\label{thm:query}
There are absolute constants $\varepsilon_0,\varepsilon_1>0$ with the
following properties.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=3pt]
\item For every sufficiently large $N$, estimating the rank of an
$N\times N$ binary matrix of row and column weights at most three to
absolute error at most $\varepsilon_0N$ requires $\Omega(N)$ row or column queries.
\item For some absolute constant $d$, estimating $\beta_2(K;\F)$ to
absolute error at most $\varepsilon_1|V(K)|$ on two-dimensional complexes
of maximum vertex degree at most $d$ requires $\Omega(|V(K)|)$ star queries.
\end{enumerate}
In both statements, the estimate must meet the stated error bound
with probability at least $2/3$ on every input. The bounds hold for
randomized adaptive algorithms with unrestricted computation, both for worst-case
expected query complexity and for worst-case query complexity.
\end{theorem}

Problem~68 of the sublinear algorithms problem list \cite{Problem68}
asks how many queries suffice to estimate sparse matrix rank. If every
row of a binary matrix has exactly two ones, the rows form the edges of
a graph on the columns. With $n$ columns and $c$ connected components,
the matrix has rank $n-c$. At bounded degree, Chazelle, Rubinfeld, and
Trevisan \cite{CRT05} estimate $c$ to within $\varepsilon n$ using a
number of queries independent of $n$ for each fixed $\varepsilon>0$.

Bogdanov, Obata, and Trevisan \cite{BOT02} proved a linear query lower
bound for testing satisfiability of bounded-degree systems $Ax=b$ over
$\F$ with three variables per equation. Only the right-hand side $b$
varies in their construction, so $\rank A$ is constant.
\Cref{thm:query}(i) proves the linear lower bound conjectured in
Problem~68 for estimating rank over $\F$,
even with at most three ones per row and column.

\Cref{sec:input} states the result of Li, Li, Han, and Liu used to construct
the two matrix distributions in \cref{sec:cosets,sec:rank-gap,sec:degree-three}.
\Cref{sec:local-limits} uses these matrices to prove \cref{thm:local-rank}.
\Cref{sec:entropy,sec:topology} treat the output entropy of the XOR rule
and second Betti numbers. \Cref{sec:queries} proves the query lower bounds.

\section{Subspaces and a trilinear form}
\label{sec:input}

The construction needs two properties of the same pair of cosets in a
binary space $Z_3$. First, a parity check that vanishes on the subspace
$B\subseteq Z_3$ and takes the value one somewhere in $Z_3$ must involve
at least $\delta n$ coordinates. Thus $B$ and its translates within $Z_3$
have the same projection onto any set of fewer than $\delta n$ coordinates
(\cref{sec:cosets}). Second, the restriction
of $T(\cdot,\cdot,b)$ to the solution spaces $Z_1,Z_2$ must vanish on
one coset and have rank at least $\rho n$ on another
(\cref{sec:rank-gap}). The sparsity conditions below let us compute
each row or column of the resulting matrix from a constant number of
coordinates of $b$.

For a vector $v$, write $\wt(v)=|\supp(v)|$. Orthogonal complements are
with respect to the standard binary dot product. We use the convention
$\min\varnothing=+\infty$ when defining minimum weights.

\begin{definition}[Algebraic assumptions]
\label[definition]{def:data}
Fix constants $K\ge1$, integers $w,\tau\ge1$, and $\rho,\delta>0$.
We require the following objects and conditions, with size parameter $n$.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=5pt]
\item Subspaces $Z_a\subseteq\F^{n_a}$ for $a=1,2,3$, with $n_3=n$ and
$n_1,n_2\le Kn$. For $a=1,2$, there is a binary matrix $H_a$ with
$Z_a=\ker H_a$ whose row and column weights are at most $w$.

\item A subspace $B\subseteq Z_3$ satisfying the minimum-weight bound
\begin{equation}
\label{eq:relative-distance}
 \min\{\wt(v):v\in B^\perp\setminus Z_3^\perp\}
 \ge\delta n.
\end{equation}

\item A trilinear form $T:\F^{n_1}\times\F^{n_2}\times\F^n\to\F$ given by
\begin{equation}
\label{eq:tensor}
 T(x,y,b)=
 \sum_{i=1}^{n_1}\sum_{j=1}^{n_2}\sum_{k=1}^{n}
 t_{ijk}x_i y_j b_k,
 \qquad t_{ijk}\in\F,
\end{equation}
such that each coordinate, in each of the three positions, occurs in at
most $\tau$ nonzero monomials. Moreover,
\begin{equation}
\label{eq:vanish}
 T(x,y,s)=0
 \qquad(x\in Z_1,\ y\in Z_2,\ s\in B).
\end{equation}

\item An integer $m\ge\rho n$ and vectors
$u_1,\ldots,u_m\in Z_1$,
$v_1,\ldots,v_m\in Z_2$, and
$z_1,\ldots,z_m\in Z_3$ satisfying
\begin{equation}
\label{eq:diagonal-tensor}
 T(u_i,v_j,z_k)=
 \begin{cases}
 1,&i=j=k,\\
 0,&\text{otherwise.}
 \end{cases}
\end{equation}
\end{enumerate}
The query algorithm may know all the objects in this definition. Only
the vector $b$ sampled from a coset is hidden.
\end{definition}

\begin{theorem}[From Li, Li, Han, and Liu \cite{LLHL26}]
\label{thm:input}
For some choice of the constants in \cref{def:data}, the conditions of
that definition hold for an unbounded increasing sequence of values of $n$.
The ratio of each value to the preceding one is at most a constant $\lambda>1$.
\end{theorem}

Arbitrarily large values of $n$ suffice for the graph sequences. The ratio
bound lets us pad a matrix to any sufficiently large dimension while keeping
the rank difference proportional to that dimension (\cref{sec:queries}).
\Cref{app:extraction} derives \cref{thm:input} from \cite{LLHL26}.

\section{Cosets that are indistinguishable under adaptive queries}
\label{sec:cosets}

Fix a set $S$ of coordinates. If the projections of $B$ and $Z_3$ onto
$S$ differed, a parity check supported on $S$ would witness the
difference. This observation gives equality of the projected
distributions on small sets. We then apply it to the set of coordinates
queried along each possible execution of an adaptive algorithm.
We write $\Unif(U)$ for the uniform distribution on a finite nonempty set $U$.

\begin{lemma}[Equality of coordinate projections]
\label[lemma]{lem:projection}
Let $B\subseteq Z\subseteq\F^n$ be linear subspaces, and let
\[
 d=\min\{\wt(v):v\in B^\perp\setminus Z^\perp\}.
\]
Here $d=+\infty$ if $B=Z$. For every $S\subseteq[n]$ with $|S|<d$,
the coordinate projection $\pi_S:\F^n\to\F^S$ satisfies
$\pi_S(B)=\pi_S(Z)$. Consequently, for every $b_*\in Z$,
\begin{equation}
\label{eq:coset-marginals}
 \pi_S\bigl(\Unif(B)\bigr)
 =
 \pi_S\bigl(\Unif(b_*+B)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
If $\pi_S(B)$ were a proper subspace of $\pi_S(Z)$, there would be a
linear functional on $\F^S$ vanishing on the former but not the latter.
Extending its coefficient vector by zero outside $S$ gives
$v\in B^\perp\setminus Z^\perp$ of weight at most $|S|$, a contradiction.
The projection of a uniform vector in $B$ is uniform on the subspace
$\pi_S(B)$, since all fibers have equal cardinality. Finally,
$\pi_S(b_*)\in\pi_S(B)$, so translating by $\pi_S(b_*)$ does not change
that uniform distribution.
\end{proof}

\begin{lemma}[Identical transcript distributions]
\label[lemma]{lem:adaptive}
Under the hypotheses of \cref{lem:projection}, every randomized adaptive
algorithm that reads fewer than $d$ coordinates of its input on every
execution has identical transcript distributions under
$\Unif(B)$ and $\Unif(b_*+B)$.
\end{lemma}

\begin{proof}
First fix the internal random tape. A leaf of the resulting decision tree
specifies a list of queried coordinates and their returned values. The
event of reaching that leaf is precisely the event that the input agrees
with those values on the queried coordinates. Repeated queries impose
no additional coordinates. By \cref{eq:coset-marginals}, this event has
the same probability under the two input distributions. This applies to
every leaf, including leaves reached by early stopping. Averaging over
the random tape proves the claim. Since equality holds for each tape,
any output computed from the tape and the transcript also has the same
law under both input distributions.
\end{proof}

\section{Constructing matrices whose ranks differ between the cosets}
\label{sec:rank-gap}

By \cref{lem:adaptive}, we can choose any shift $b_*\in Z_3$ and keep
the cosets indistinguishable to algorithms reading fewer than $\delta n$
coordinates. We now choose the shift to make the rank of
$T(\cdot,\cdot,b)$ on $Z_1\times Z_2$ differ between the cosets. We then
construct a sparse matrix with the same rank difference. Each of its
rows and columns can be computed from at most $\tau$ coordinates of $b$.
Throughout this section, $Z_a=\ker H_a$ for $a=1,2$, as in \cref{def:data}.

Put $r_a=\rank H_a$, and let $G_a\in\F^{n_a\times(n_a-r_a)}$ have
columns forming a basis of $Z_a$, for $a=1,2$.
These possibly dense matrices are used only in the analysis.
For $b\in\F^n$, define matrices $D_b\in\F^{n_1\times n_2}$ and
$K_b\in\F^{(n_1-r_1)\times(n_2-r_2)}$ by
\begin{equation}
\label{eq:D}
 (D_b)_{ij}=\sum_{k=1}^n t_{ijk}b_k,
 \qquad
 K_b=G_1^{\mathsf T}D_bG_2.
\end{equation}
Thus $x^{\mathsf T}D_by=T(x,y,b)$, and $K_b$ represents the restriction
of this bilinear form to $Z_1\times Z_2$. Each row and column of $D_b$ has at
most $\tau$ potential nonzero positions. A complete row or column can
be computed by reading at most $\tau$ coordinates of $b$.

For each $k$, the matrix $(T(u_i,v_j,z_k))_{i,j=1}^m$ in
\cref{eq:diagonal-tensor} has a single one, in position $(k,k)$. To obtain all
$m$ diagonal entries at once, set
\begin{equation}
\label{eq:secret-distributions}
 b_*:=\sum_{k=1}^m z_k,
 \qquad
 \mu_0:=\Unif(B),
 \qquad
 \mu_1:=\Unif(b_*+B).
\end{equation}

\begin{lemma}[Rank of $K_b$ on the two cosets]
\label[lemma]{lem:restricted-gap}
For every $b\in B$, $K_b=0$. For every $b\in b_*+B$,
$K_b=K_{b_*}$ and $\rank K_{b_*}\ge m$.
\end{lemma}

\begin{proof}
The first assertion is exactly \cref{eq:vanish}, applied to basis vectors
of $Z_1$ and $Z_2$. Linearity in the third argument then gives
$K_{b_*+s}=K_{b_*}$ for $s\in B$. By \cref{eq:diagonal-tensor},
\[
 T(u_i,v_j,b_*)
 =
 \sum_{k=1}^m T(u_i,v_j,z_k)
 =
 \mathbf 1_{i=j}.
\]
Let $P\in\F^{(n_1-r_1)\times m}$ and
$Q\in\F^{(n_2-r_2)\times m}$ have as columns the coordinates of
$u_i$ and $v_i$ in the bases $G_1$ and $G_2$, respectively. Then
$P^{\mathsf T}K_{b_*}Q=I_m$, so
$\rank K_{b_*}\ge m$.
\end{proof}

We next construct a sparse matrix whose rank is $\rank K_b$ plus a term
independent of $b$. We encode $\ker K_b$ with sparse equations, avoiding
the possibly dense bases $G_1,G_2$ in the input.
For $y\in Z_2$, the condition $T(x,y,b)=0$ for every $x\in Z_1$ is
equivalent to $D_by\in Z_1^\perp=\im H_1^{\mathsf T}$. To encode this
condition with a unique auxiliary vector, first retain
a maximal independent subset of the rows of each $H_a$, $a=1,2$,
and continue to call the resulting $r_a\times n_a$ matrix $H_a$.
This preserves its kernel and sparsity, while making
$H_a^{\mathsf T}$ injective. We choose the rows using $H_a$ alone.
Now $D_by\in Z_1^\perp$ holds exactly when there is a unique
$z\in\F^{r_1}$ with $D_by+H_1^{\mathsf T}z=0$.
Together with $H_2y=0$, this equation gives the matrix
\begin{equation}
\label{eq:block-matrix}
 M_b=
 \begin{pmatrix}
   H_2&0\\
   D_b&H_1^{\mathsf T}
 \end{pmatrix}
 \in\F^{(n_1+r_2)\times(n_2+r_1)}.
\end{equation}

\begin{lemma}[Rank of $M_b$]
\label[lemma]{lem:block-rank}
For every $b\in\F^n$,
\begin{equation}
\label{eq:block-rank}
 \rank M_b=r_1+r_2+\rank K_b.
\end{equation}
\end{lemma}

\begin{proof}
Every $y\in Z_2$ can be written uniquely as $G_2a$ with $a\in\F^{n_2-r_2}$. Since
$K_b=G_1^{\mathsf T}D_bG_2$, the condition $K_ba=0$ says exactly that
$D_by\in Z_1^\perp$. For each such $a$ there is a unique $z$ with
$H_1^{\mathsf T}z=D_by$. The map $a\mapsto (G_2a,z)$ is thus a linear
isomorphism from $\ker K_b$ to $\ker M_b$. Therefore
\[
 \dim\ker M_b=(n_2-r_2)-\rank K_b.
\]
Subtracting from the number $n_2+r_1$ of columns proves the identity.
\end{proof}

\begin{proposition}[Two distributions on sparse matrices]
\label[proposition]{prop:sparse-hard}
Sampling $b\sim\mu_i$ and returning $M_b$ defines a matrix distribution
for each $i=0,1$. These distributions satisfy the following properties:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=3pt]
\item $\rank M_b=r_1+r_2$ for $b\in B$, and
$\rank M_b=r_1+r_2+\rank K_{b_*}$ for $b\in b_*+B$, where
$\rank K_{b_*}\ge\rho n$;
\item each row and column has at most $D:=w+\tau$ positions that can
be nonzero as $b$ varies;
\item every full row or column query is simulated using at most $\tau$
coordinate queries to $b$;
\item every adaptive matrix algorithm using $q$ queries with
$\tau q<\delta n$ has exactly the same transcript distribution under the two
distributions.
\end{enumerate}
\end{proposition}

\begin{proof}
The rank formula follows from \cref{lem:restricted-gap,lem:block-rank}.
Each row or column of $M_b$ has at most $w$ nonzero entries from
$H_2$ or $H_1^{\mathsf T}$, both of which are known, and at most $\tau$
potential nonzero positions from $D_b$. By \cref{eq:D}, row $i$ of $D_b$
depends only on those $b_k$ for which $t_{ijk}=1$ for some $j$.
At most $\tau$ nonzero monomials contain $x_i$, so there are at most
$\tau$ such indices $k$. The same argument for column $j$ counts the
monomials containing $y_j$. Thus $q$
matrix queries can be simulated by at most $\tau q$ coordinate queries. When
$\tau q<\delta n$, \cref{lem:adaptive,eq:relative-distance} give identical
distributions for the simulated transcripts.
\end{proof}

\section{Reducing row and column weights to three}
\label{sec:degree-three}

Yuster \cite[Theorem~1.1]{Yuster08} transforms a square matrix into a
square matrix of the same nullity with at most three nonzero entries
per row and column. Edelsbrunner and Parsa \cite[Theorem~4.1]{EP14}
give a related reduction for computing the rank of a binary matrix.
For our family $M_b$, we also need row and column labels independent of
$b$ and a way to read each row or column from a constant number of
coordinates of $b$.

We modify the equations of $M_b$ in two steps. We limit the number
of occurrences of each variable by giving its occurrences separate
copies and equating successive copies. We then split each long equation
into equations for partial sums. Every original solution will extend
uniquely to the new variables, which is enough to preserve the rank
difference as long as the new dimensions are the same for every $b$.

For this reason we allocate copies for all positions that \emph{can} be
nonzero. Allocating them only for entries that are one could make the
dimensions themselves reveal information about $b$ before the first
query. The following lemma applies to any family $M(b)$ with a known
set of potential nonzero positions.

\begin{lemma}[Reduction preserving nullity]
\label[lemma]{lem:degree-three}
Let $D\ge1$ be an integer, and let $M(b)\in\F^{p\times q}$ be indexed by
$b\in\F^n$. Suppose a set of positions
$\mathcal P\subseteq[p]\times[q]$ is known to the algorithm and satisfies
$\supp M(b)\subseteq\mathcal P$ for every $b$. The set $\mathcal P$ does
not depend on $b$. Assume that $\mathcal P$ has at most $D$ positions in each
row and column, and every potentially nonzero coefficient can be
computed from at most $L$ coordinates of $b$. There is a matrix
$\widehat M(b)\in\F^{p'\times q'}$ with
$p',q'\le(D+2)(p+q)$ such that:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=3pt]
\item every row and column has at most three nonzero entries;
\item $\dim\ker\widehat M(b)=\dim\ker M(b)$, and hence
\begin{equation}
\label{eq:gadget-rank}
 \rank\widehat M(b)=q'-q+\rank M(b);
\end{equation}
\item the dimensions and indexing do not depend on $b$;
\item each full row or column query to $\widehat M(b)$ is answered by
reading at most $L$ coordinates of $b$.
\end{enumerate}
Adding zero rows or columns to make the matrix square of dimension
$\max\{p',q'\}$ preserves its rank and the query bound in (iv).
\end{lemma}

\begin{proof}
We define $\widehat M(b)$ as the coefficient matrix of a new system:
its columns are the variables below, and its rows are their constraints.
For each original variable $x_j$ in $M(b)x=0$, create copies
$x_{j,1},\ldots,x_{j,D}$ and impose
\begin{equation}
\label{eq:copy-chain}
 x_{j,t}+x_{j,t+1}=0
 \qquad(1\le t<D).
\end{equation}
Assign distinct copies to the potential occurrences of $x_j$ in
$\mathcal P$. Unused copies are retained. This assignment is known to the
algorithm and does not depend on $b$.

List the positions of $\mathcal P$ in each row $i$ in increasing column
order. For the $t$th position in this list, let $a_{i,t}(b)$ be its
coefficient and let $x(i,t)$ be the copy assigned to it. To accumulate
the row sum, introduce variables $y_{i,0},\ldots,y_{i,D}$ and impose
\begin{equation}
\label{eq:partial-sums}
 y_{i,0}=0,\qquad y_{i,D}=0,\qquad
 y_{i,t-1}+y_{i,t}
 +a_{i,t}(b)x(i,t)=0
 \quad(1\le t\le D).
\end{equation}
If the list for row $i$ has fewer than $t$ positions, omit the last term
in the $t$th equation.

Every equation has at most three variables. Each $x$-copy belongs to
at most two equations in \cref{eq:copy-chain} and one equation in
\cref{eq:partial-sums}. Each $y$-variable belongs to exactly two equations,
counting the endpoint conditions. Thus the column weights are also at
most three.

The copy equations identify all copies of each original variable.
Starting with $y_{i,0}=0$, the recurrence in \cref{eq:partial-sums}
determines the $y$-variables uniquely from the original variables.
The additional condition $y_{i,D}=0$ is precisely the original row
equation. Restriction to one
copy of each $x_j$ is therefore a linear isomorphism between the two
kernels. Counting equations and variables gives
\begin{align}
 p'&=(D-1)q+(D+2)p,
 \label{eq:gadget-rows}\\
 q'&=Dq+(D+1)p.
 \label{eq:gadget-cols}
\end{align}
Both are at most $(D+2)(p+q)$, and rank-nullity gives
\cref{eq:gadget-rank}.

A partial-sum equation contains at most one coefficient $a_{i,t}(b)$,
and the copy $x(i,t)$ occurs in no other partial-sum equation. Thus each
new row or column contains at most one coefficient that depends on $b$.
Its position is known, and its value can be computed by reading at most
$L$ coordinates of $b$. Adding zero rows or columns preserves the rank
and requires no further queries to $b$.
\end{proof}

Applying the lemma to $M_b$ gives the matrices we use in both the graph
construction and the query lower bound.

\begin{corollary}[Two distributions on square matrices]
\label[corollary]{cor:degree-three-hard}
Suppose the conditions of \cref{def:data} hold for $n$. There is a family
$A_b\in\F^{N_0\times N_0}$, $b\in\F^n$, with row and column weights
at most three. The dimension and row and column labels are independent
of $b$, and $\rho n\le N_0\le Cn$ for a constant $C$ depending only on
the constants in \cref{def:data}. Each full row or column query to $A_b$
can be simulated using at most $\tau$ coordinates of $b$.

Let $\mu_0=\Unif(B)$ and $\mu_1=\Unif(b_*+B)$, with
$b_*=\sum_{k=1}^m z_k$ as in \cref{eq:secret-distributions}.
The rank of $A_b$ is $R_0(n)$ for every $b\in B$ and $R_1(n)$ for every
$b\in b_*+B$, where $R_1(n)-R_0(n)\ge\rho n$. Every
adaptive algorithm making $q$ queries to $A_b$, with $\tau q<\delta n$,
has the same transcript
distribution under $b\sim\mu_0$ and $b\sim\mu_1$.
\end{corollary}

\begin{proof}
For \cref{eq:block-matrix}, put
$p=n_1+r_2$ and $q=n_2+r_1$. Then
\[
 p+q\le2(n_1+n_2)\le4Kn.
\]
There are at most $D=w+\tau$ potentially nonzero positions in each
row and column, and each coefficient is computable from at most
$\tau$ coordinates of $b$.
Apply \cref{lem:degree-three} with $L=\tau$, obtaining a matrix with
dimensions $p',q'$. Pad to a square of dimension $N_0=\max\{p',q'\}$
and call the result $A_b$. Put
\begin{equation}
\label{eq:size-constant}
 C=4K(D+2).
\end{equation}
Both $p'$ and $q'$ are at most
\[
 (D+2)(p+q)\le Cn.
\]
By \cref{eq:gadget-rank}, the rank increases by $q'-q$ for every $b$.
The two ranks therefore still differ by at least $\rho n$.
Since their difference is at most $N_0$,
we also have $N_0\ge\rho n$. The new query simulation still uses
at most $\tau$ coordinates of $b$ per query. Now apply
\cref{lem:adaptive}.
\end{proof}

\section{The same local limit with different normalized ranks}
\label{sec:local-limits}

The rank of $A_b$ depends on which coset contains $b$. For an algorithm
making fewer than $\delta n/\tau$ queries, however, the transcript has
the same distribution under $b\sim\mu_0$ and $b\sim\mu_1$. To obtain a
deterministic graph for each coset, we take the disjoint union of the
graphs associated with its vectors.

For a square binary matrix $A$, let $G(A)$ have one vertex per row and
one per column, with an edge between row $i$ and column $j$ exactly when
$A_{ij}=1$. It is a simple bipartite graph, and
\begin{equation}
\label{eq:symmetric-embedding}
 \adj(G(A))=
 \begin{pmatrix}
 0&A\\
 A^{\mathsf T}&0
 \end{pmatrix}.
\end{equation}
Its kernel is $\ker A^{\mathsf T}\oplus\ker A$, so its rank is $2\rank A$.
If $A$ is $N_0\times N_0$, then
$r_{\F}(G(A))=\rank A/N_0$. A full adjacency-list query is a full
row or column query to $A$.

\begin{proof}[Proof of \cref{thm:local-rank}]
For each $n$ in the sequence of \cref{thm:input}, take the matrices $A_b$
of \cref{cor:degree-three-hard}. Their common dimension satisfies
$\rho n\le N_0=N_0(n)\le Cn$. Their ranks are $R_0(n)$ for $b\in B$
and $R_1(n)$ for $b\in b_*+B$.
Define two deterministic graphs by taking all vectors in each coset:
\begin{equation}
\label{eq:coset-unions}
 \Gamma_n^0=\bigsqcup_{b\in B}G(A_b),
 \qquad
 \Gamma_n^1=\bigsqcup_{b\in B}G(A_{b_*+b}).
\end{equation}
The graphs have the same order, $2N_0|B|$, which tends to infinity.
Every summand in $\Gamma_n^i$ has adjacency rank $2R_i(n)$.
By additivity of rank over disjoint unions,
\begin{equation}
\label{eq:rank-density-gap}
 r_{\F}(\Gamma_n^1)-r_{\F}(\Gamma_n^0)
 =
 \frac{R_1(n)-R_0(n)}{N_0}
 \ge\frac{\rho}{C}.
\end{equation}

Now fix a radius $R$. Since the summands have equal order, a uniform
root in $\Gamma_n^i$ can be sampled by drawing $b\sim\mu_i$ and choosing
a vertex independently from the common $2N_0$ row and column labels.
Starting at that vertex, read the adjacency lists of the vertices in the
radius-$R$ ball, including those on its boundary, and retain the induced
rooted graph. At degree three this takes at most $q_R$ queries, where
$q_R$ depends only on $R$. For all sufficiently large $n$ we have
$\tau q_R<\delta n$, so \cref{cor:degree-three-hard} gives identical
distributions for the exploration transcripts under $\mu_0$ and $\mu_1$.
Forgetting the labels gives
\begin{equation}
\label{eq:exact-local-profiles}
 \nu_R(\Gamma_n^0)=\nu_R(\Gamma_n^1)
 \qquad\text{for all sufficiently large }n.
\end{equation}
There are finitely many rooted radius-$R$ types at a fixed degree bound,
so their probability distributions form a compact simplex.
A diagonal subsequence argument makes $(\Gamma_n^0)$ locally convergent;
\cref{eq:exact-local-profiles} gives the same limit for $(\Gamma_n^1)$.
Both normalized ranks lie in $[0,1]$, so along a further subsequence
they converge to limits $a_0$ and $a_1$. By \cref{eq:rank-density-gap},
$a_1-a_0\ge\rho/C>0$. Relabel the subsequences
$G_j^0,G_j^1$. Interleaving them preserves their common local limit
but makes normalized rank nonconvergent.

Finally, a binary matrix has the same rank over $\F$ and over every
extension field of characteristic two: the nonzero minors defining its
rank remain nonzero, and all larger minors remain zero. This proves
the last assertion.
\end{proof}

\begin{remark}
The disjoint unions in \cref{eq:coset-unions} can have exponentially
many vertices in $n$. The query lower bound in \cref{sec:queries}
concerns a single matrix $A_b$. Its dimension is $\Theta(n)$, so the
threshold of $\delta n/\tau$ queries is linear in that dimension.
\end{remark}

\begin{corollary}[An interval of limiting normalized ranks]
\label[corollary]{cor:interval}
For the local limit $\mu$ in \cref{thm:local-rank}, every
$a\in[a_0,a_1]$ is the limiting normalized adjacency rank over $\F$ of some
sequence of simple bipartite graphs of maximum degree three converging
to $\mu$.
\end{corollary}

\begin{proof}
For $\theta\in[0,1]$, take the disjoint union of $p_j$ copies of $G_j^0$
and $q_j$ copies of $G_j^1$, with $p_j/(p_j+q_j)\to\theta$. Since
$|V(G_j^0)|=|V(G_j^1)|$, the fraction of vertices in copies of $G_j^0$
is $p_j/(p_j+q_j)$. Both the rooted neighborhood distributions and the
normalized ranks are averaged with these same weights. The local limit remains
$\mu$ and the normalized rank converges to $\theta a_0+(1-\theta)a_1$.
\end{proof}

\paragraph{Contrast with real rank.}
By \cite[Theorem~4]{ATV}, the masses at zero of the real adjacency
spectral measures converge along the interleaved sequence. Each such
mass equals one minus the normalized real rank. Hence
\[
 \lim_j r_{\mathbb R}(G_j^0)
 =
 \lim_j r_{\mathbb R}(G_j^1),
 \qquad
 \lim_j r_{\F}(G_j^0)
 \ne
 \lim_j r_{\F}(G_j^1).
\]

\section{Entropy and the number of solutions}
\label{sec:entropy}

For the XOR rule \cref{eq:xor-rule}, the entire output vector is
$Y=\adj(G)X$. We compute $H(Y)$ from the rank of $\adj(G)$. To find the
distribution of the colors $(X_v,Y_v)$ in a ball of radius $R$, it
suffices to know the underlying ball of radius $R+1$.

\begin{lemma}
\label[lemma]{lem:entropy}
Let $A\in\F^{m\times n}$ and let $X$ be uniform on $\F^n$. Then
\[
 H(AX)=\rank A,
 \qquad
 \log_2|\ker A|=n-\rank A.
\]
\end{lemma}

\begin{proof}
Every element of $\im A$ has the same number of preimages,
$|\ker A|=2^{n-\rank A}$. Thus $AX$ is uniform on the $2^{\rank A}$
elements of $\im A$ and has entropy $\rank A$ bits.
\end{proof}

\begin{proof}[Proof of \cref{cor:entropy}]
Applying \cref{lem:entropy} to $Y=\adj(G)X$ gives
\[
 \frac{H(Y)}{|V(G)|}=r_{\F}(G).
\]
The colors $(X_v,Y_v)$ in a radius-$R$ ball are determined by
the underlying radius-$(R+1)$ ball and the independent input bits there.
The distribution of a colored rooted radius-$R$ ball is therefore
determined by $\nu_{R+1}(G)$. The two graph sequences have the same
limits of $\nu_{R+1}(G)$ for every $R$, so their distributions of rooted
colored neighborhoods also have the same limits. By \cref{thm:local-rank},
the output entropies per vertex tend to $a_0$ and $a_1$, respectively.
\end{proof}

We can also count the assignments $x\in\F^{V(G)}$ satisfying
$\sum_{u\sim v}x_u=0$ at every vertex $v$. These are precisely the
vectors in $\ker\adj(G)$, so there are $2^{|V(G)|-\rank\adj(G)}$
solutions. The base-two logarithm of their number, divided by $|V(G)|$,
is $1-r_{\F}(G)$ and hence tends to $1-a_i$ along $(G_j^i)$.

\section{From matrix rank to the second Betti number}
\label{sec:topology}

We adapt the construction of Edelsbrunner and Parsa \cite[Section~3]{EP14}
to obtain simplicial complexes of bounded vertex degree whose vertex
set does not depend on the matrix entries. Let $A$ be an $N\times N$
binary matrix with at most three ones per row and column. Represent
each row by a triangulated surface and each column by a cycle. Attach
each row surface to the cycles corresponding to the ones in that row.
A set of row surfaces has zero boundary exactly when an even number of
the chosen surfaces meet each column cycle. These are the equations
$A^{\mathsf T}x=0$, so the space of such choices has dimension
$N-\rank A$.

To transfer the query lower bound, we must also keep the vertex labels
and number of vertices independent of the entries of $A$, and answer
each star query with a bounded number of row or column queries. We achieve
this by reserving vertices for both a disk and a cylinder at each of
three boundary cycles of a row surface. We use one of the two pieces
and leave the unused vertices isolated.

\begin{lemma}
\label[lemma]{lem:topological-realization}
There are absolute integers $c_{\mathrm{top}},d_{\mathrm{top}}$ such that
every $A\in\F^{N\times N}$ of row and column weights at most three has
an associated two-dimensional simplicial complex $K(A)$ with:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=3pt]
\item exactly $c_{\mathrm{top}}N$ vertices, on a label set independent of $A$;
\item maximum vertex degree at most $d_{\mathrm{top}}$;
\item $\beta_2(K(A);\F)=N-\rank A$;
\item simulation of each star query using at most four full row or
column queries to $A$.
\end{enumerate}
For square matrices $A$ and $A'$ of row and column weights at most three,
$K(A\oplus A')$ is isomorphic to the disjoint union of $K(A)$ and $K(A')$.
\end{lemma}

\begin{proof}
\emph{Fixed pieces.}
Choose a triangulated sphere with three disjoint open disks removed,
whose three boundary cycles have a common constant length $h$.
Also fix a triangulated disk with an $h$-cycle boundary and a
triangulated cylinder with two $h$-cycle boundaries. Choose the
triangulations so that any edge or triangle whose vertices all lie on
boundary cycles is already a face of those cycles. Such triangulations
can be obtained by subdivision; choose them once and for all.
Number the vertices of each boundary cycle from $1$ to $h$ in cyclic
order, and identify vertices with the same number whenever two cycles
are glued. Vertices outside the boundary cycles are distinct for different
pieces. Thus gluing along whole
boundary cycles produces a simplicial complex: simplices from different
pieces can coincide only on their shared boundary cycles.

For each column $j$, create a disjoint $h$-cycle $C_j$ numbered in the
same way. For each row $i$, create a disjoint copy $P_i$ of the three-holed sphere, with
boundary cycles numbered $1,2,3$. At each boundary cycle, reserve
distinct sets of interior vertices for a disk and a cylinder.
The cylinder's other boundary will use the vertices of a column cycle.
All these reserved vertices remain in the vertex set, even if unused.
The total number of vertices in the cycles $C_j$, the surfaces $P_i$,
and the sets reserved for disks and cylinders is $c_{\mathrm{top}}N$
for a fixed integer $c_{\mathrm{top}}$.

\emph{Connecting the pieces.}
Read the nonzero columns in row $i$ in increasing order, say
$j_1,\ldots,j_{d_i}$, where $d_i\le3$. For $t\le d_i$, attach
the cylinder joining boundary cycle $t$ of $P_i$ to $C_{j_t}$.
Cap each remaining boundary cycle of $P_i$ with the reserved disk.
Vertices reserved for an unused disk or cylinder are isolated.
The resulting surface $S_i$ is connected and has $d_i$ boundary
components, one at each $C_{j_t}$. If $d_i=0$, $S_i$ is a sphere.
The surfaces have disjoint interiors. At most three of them meet along
any $C_j$, which gives a uniform bound on the vertex degree.
For a block diagonal matrix $A\oplus A'$, the surfaces for each block
attach only to cycles for that block. This gives the claimed disjoint union.

\emph{Counting triangle sets with zero boundary.}
Assign a coefficient in $\F$ to every triangle. The assignment has zero
boundary if the sum of triangle coefficients incident to each edge is
zero. An interior edge of $S_i$ belongs to exactly two of its
triangles, so those two coefficients must agree. Any two triangles of
the connected surface $S_i$ can be joined through such interior edges.
Consequently, all triangles in $S_i$ have a common coefficient $x_i$.
This also holds when $d_i=0$ and $S_i$ is a sphere.

It remains to check the edges of each cycle $C_j$.
Each surface $S_i$ attached to $C_j$ contributes one triangle at each
edge of $C_j$. The boundary coefficient at every such edge is therefore
$\sum_i A_{ij}x_i$. Thus the assignments with zero boundary are in linear
bijection with
\[
 \{x\in\F^N:A^{\mathsf T}x=0\}.
\]
The unused isolated vertices contribute no triangles or constraints.
Since $K(A)$ has no three-dimensional simplices, its second Betti
number is the dimension of the kernel of its boundary matrix, namely
$N-\rank A$. This proves (iii).

\emph{Answering a star query.}
For a vertex of $P_i$ or an interior vertex reserved for one of its
disks or cylinders, row $i$ determines the entire star. Its sorted
support specifies which pieces are used and where each cylinder is
attached. For a vertex on $C_j$, query column $j$
to find the incident rows. For each such row $i$, the position of $j$
in its sorted support identifies the cylinder attached to $C_j$.
Its triangles are then known from the fixed triangulation. One column
query and at most three row queries therefore recover the star.
\end{proof}

\begin{proof}[Proof of \cref{thm:betti}]
For each $n$ in \cref{thm:input}, apply \cref{lem:topological-realization}
to the matrices $A_b$ of \cref{cor:degree-three-hard}. Their common dimension is
$N_0=N_0(n)$, and $\rank A_b$ is $R_0(n)$ for $b\in B$ and $R_1(n)$
for $b\in b_*+B$.
Take the two deterministic complexes
\[
 \mathcal K_n^0=\bigsqcup_{b\in B}K(A_b),
 \qquad
 \mathcal K_n^1=\bigsqcup_{b\in B}K(A_{b_*+b}).
\]
Each summand in $\mathcal K_n^i$ has $c_{\mathrm{top}}N_0$ vertices and
second Betti number $N_0-R_i(n)$. Both unions have
$c_{\mathrm{top}}N_0|B|$ vertices, and this number tends to infinity.
By additivity of the second Betti number,
\[
 \frac{\beta_2(\mathcal K_n^i;\F)}{|V(\mathcal K_n^i)|}
 =\frac{N_0-R_i(n)}{c_{\mathrm{top}}N_0}.
\]
The normalized second Betti number is larger for $i=0$, by at least
$\rho/(c_{\mathrm{top}}C)$, since $R_1(n)-R_0(n)\ge\rho n$ and $N_0\le Cn$.

As in the graph construction, a uniform root in $\mathcal K_n^i$ samples
$b\sim\mu_i$ followed by a uniform vertex label independent of $b$.
At bounded degree, exploring a ball of fixed radius takes a bounded
number of star queries. Each costs at most four matrix queries, so for
all sufficiently large $n$ the exploration uses fewer than $\delta n/\tau$
matrix queries. \Cref{cor:degree-three-hard} now gives identical laws
for the rooted balls in the two unions.

There are finitely many rooted simplicial ball types at each radius
for this degree bound. As in \cref{sec:local-limits}, take a diagonal
subsequence with a common local limit and then a subsequence along which
both normalized second Betti numbers converge. They lie in $[0,1/c_{\mathrm{top}}]$
and their gap persists. Interleaving the two sequences gives
nonconvergence. The ranks of the boundary matrices, and hence the
Betti numbers, are unchanged on extending scalars in characteristic two.
\end{proof}

For these same complexes the normalized second Betti numbers over $\mathbb R$
have a common limit by Elek's theorem \cite{Elek09}. The complexes can have
three surfaces meeting along a cycle $C_j$, as well as isolated
vertices.

\section{Proof of the query lower bounds}
\label{sec:queries}

For each $n$ in \cref{thm:input}, draw $b$ uniformly from one of the two
cosets and let the algorithm query the matrix $A_b$ of \cref{cor:degree-three-hard}.
Its rank is $R_0(n)$ if $b\in B$ and $R_1(n)$ if $b\in b_*+B$, with
$R_1(n)-R_0(n)\ge\rho n$. Fewer than $\delta n/\tau$ row or column
queries give the same transcript distribution in both cases. To obtain
a lower bound at every sufficiently large dimension $N$, we pad $A_b$
with zeros while keeping the rank difference proportional to $N$.

The algorithm may know all the objects in \cref{def:data}, the shift $b_*$,
the construction of $A_b$, and the two ranks $R_0(n),R_1(n)$. It can
therefore choose a threshold between the ranks before making any queries.

\begin{proof}[Proof of \cref{thm:query}(i)]
Let $C$ be the constant in \cref{cor:degree-three-hard}, and let
$\lambda$ bound the ratio of successive values of $n$ in \cref{thm:input}.
For sufficiently large $N$, choose the largest $n$ in that sequence
with $Cn\le N$. Then
\[
 \frac{N}{C\lambda}<n\le\frac NC.
\]
Indeed, the next value in the sequence exceeds $N/C$ and is at most $\lambda n$.
Choose $\varepsilon_0=\rho/(8C\lambda)$ and pad the matrices of
\cref{cor:degree-three-hard} with zero rows and
columns to dimension $N$. Their respective ranks $R_0(n),R_1(n)$ still satisfy
\[
 R_1(n)-R_0(n)\ge\rho n>8\varepsilon_0N.
\]
If the estimate is within $\varepsilon_0N$ of the rank, comparing it
with $R_0(n)+\rho n/2$ identifies the coset containing $b$. Choose
one of the two cosets with equal probability. An estimator that meets the error
bound with probability at least $2/3$ on every input then identifies
the coset with probability at least $2/3$.

Queries to the padded rows or columns return empty supports. All other
queries are answered by the original matrix. Thus any algorithm limited
to fewer than $\delta n/\tau$ queries has the same output distribution
for either choice of coset, by \cref{cor:degree-three-hard}. Its probability
of guessing the coset is therefore exactly $1/2$. Since $n>N/(C\lambda)$, this
proves the $\Omega(N)$ worst-case lower bound.

For expected complexity let
$q_0=\floor*{\delta n/(2\tau)}$.
Truncate the distinguisher after $q_0$ queries, giving any fixed answer
if it has not halted. The truncated algorithm guesses the coset correctly
with probability $1/2$. If the original algorithm has worst-case expected query count
$T$, Markov's inequality bounds the truncation probability by $T/q_0$.
Thus
\[
 \frac12\ge\frac23-\frac{T}{q_0},
 \qquad
 T\ge\frac{q_0}{6}=\Omega(N).
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:query}(ii)]
Let $M$ be the target vertex count, put
$N=\floor*{M/c_{\mathrm{top}}}$, and take a matrix $A$ of dimension $N$.
Form $K(A)$ from \cref{lem:topological-realization} and pad it to $M$
vertices with isolated vertices. Its second Betti number is still
$N-\rank A$. Given an estimate $\widehat\beta$ of this Betti number,
we return $N-\widehat\beta$ as the rank estimate. The absolute errors
are equal.

Choose $\varepsilon_1=\varepsilon_0/(2c_{\mathrm{top}})$.
For $N\ge1$, we have $M<c_{\mathrm{top}}(N+1)\le 2c_{\mathrm{top}}N$,
so an estimate of the second Betti number within $\varepsilon_1 M$ of its
true value yields a rank estimate within $\varepsilon_0 N$ of the true rank.
A star query on an added vertex can be answered from
its label alone, and every other star query takes at most four matrix
queries. The simulation therefore preserves the success probability and
multiplies either the worst-case or the expected query count by at most
four. Part~(i) requires $\Omega(N)=\Omega(M)$ queries.
\end{proof}

The same matrix lower bound applies to indexed adjacency-list queries.
One row or column query returns all neighbors of the corresponding vertex
in $G(A)$. Sorting them by label answers a query for the neighbor at any
specified index. Conversely, the degree bound lets us read the entire list
with a constant number of indexed queries. By \cref{eq:symmetric-embedding},
a graph adjacency-list query on $G(A)$ reads one row or column of $A$,
and $r_{\F}(G(A))=\rank A/N$ for $A$ of dimension $N$.
Thus estimating normalized adjacency rank over $\F$ to absolute error
$\varepsilon_0$ requires linearly many queries even on bipartite graphs
of maximum degree three. By \cref{lem:entropy}, the same lower bound
holds for estimating the output entropy per vertex of the XOR rule
given adjacency-list access to the graph.

\section{Scope}
\label{sec:scope}

The two graph sequences have different limiting normalized adjacency ranks
over every field of characteristic two. The argument leaves open what
happens in odd characteristic. The construction takes disjoint unions
indexed by the vectors in each coset. It does not prescribe a regular tree
as the local limit. M\'esz\'aros \cite[Question~1.3]{Meszaros21} asks
whether, for every prime $p$ and every sequence of $d$-regular graphs
$G_j$ whose girth tends to infinity, the dimension of the kernel of
$\adj(G_j)$ over $\mathbb F_p$, divided by $|V(G_j)|$, tends to zero.
Our construction also does not give a tower of connected finite covers
along a prescribed chain of finite-index normal subgroups of a fixed group.

\appendix
\section{The construction of Li, Li, Han, and Liu}
\label[appendix]{app:extraction}

We derive \cref{thm:input} from the construction of Li, Li, Han, and Liu
\cite{LLHL26}. The three spaces in \cref{def:data} are binary cocycle
spaces in their three code blocks. The distance of the third block and
a cup product on the three blocks supply the two properties used in the
rank construction.

\paragraph{The spaces and the distance bound.}
Use the fixed coefficient field $\mathbb E$ and the $\F$-basis $\beta$
of \cite[Section~2.1]{LLHL26}. Write $[x]_\beta$ for the binary coordinates
of a cochain $x$. Let $n_a$ be the binary blocklength of block $a$, and
set $n=n_3$. In terms of the binary check matrices of
\cite[Definition~2.1]{LLHL26}, take
\[
 Z_a=\ker H_{Z,a}\quad(a=1,2,3),\qquad
 H_a=H_{Z,a}\quad(a=1,2),\qquad
 B=\im H_{X,3}^{\mathsf T}.
\]
Here $B$ consists of the coboundaries in block three, so $B\subseteq Z_3$.
Li, Li, Han, and Liu use the trace-dual basis for chains. In these coordinates the
binary dot product is the field trace of the chain--cochain pairing
\cite[equation~(2.6)]{LLHL26}. The cycles of the third block thus form
$B^\perp=\ker H_{X,3}$, and the boundaries form
$Z_3^\perp=\im H_{Z,3}^{\mathsf T}$. The least weight of a cycle
outside the boundaries is the $Z$-distance
\cite[equation~(2.9)]{LLHL26}. This is the minimum in \cref{eq:relative-distance}.

\paragraph{The trilinear form.}
Write $\widetilde u_{a,i}$ and $\xi_i$ for the selected cocycles and
cycles in \cite[equation~(3.222)]{LLHL26}. Set
$\xi_{[m]}=\sum_{i=1}^m\xi_i$ and choose $\theta\in\mathbb E$ with
$\Tr_{\mathbb E/\F}(\theta)=1$. For cochains $x,y,z$ in the respective
blocks, define the binary trilinear form
\[
 T([x]_\beta,[y]_\beta,[z]_\beta)
 =\Tr_{\mathbb E/\F}\bigl(\theta\langle x\smile y\smile z,\xi_{[m]}\rangle\bigr).
\]
For cocycles $x,y$, pairing with the cycle $\xi_{[m]}$ depends only on
the cohomology class of a third cocycle $z$
\cite[Definition~2.5 and Proposition~2.10]{LLHL26}. When $[z]_\beta\in B$,
that class is zero, which gives \cref{eq:vanish}. Now take
\[
 u_i=[\widetilde u_{1,i}]_\beta,\qquad
 v_i=[\widetilde u_{2,i}]_\beta,\qquad
 z_i=[\widetilde u_{3,i}]_\beta .
\]
The cup product $\widetilde u_{1,i}\smile\widetilde u_{2,j}\smile
\widetilde u_{3,k}$ pairs to one with $\xi_t$ when $i=j=k=t$, and to
zero otherwise \cite[equations~(3.223)--(3.226)]{LLHL26}. Its pairing
with $\xi_{[m]}$ is therefore one exactly when $i=j=k$. Applying $c\mapsto\Tr_{\mathbb E/\F}(\theta c)$
preserves both values and proves \cref{eq:diagonal-tensor}.

\paragraph{Sparsity and sizes.}
Section~3.4 of \cite{LLHL26} bounds the row and column weights of the
binary check matrices and the number of cubic monomials containing each
binary coordinate, giving $w$ and $\tau$ in \cref{def:data}. It also
gives $Z$-distance at least $\delta n$ in the third block.
Their Theorem~3.11 applies to every sufficiently large even
$r$ with $R=2^r$. At these parameters $n_a=\Theta(R^2)$ in all three
blocks and $m=\Omega(R^2)$, so $n_1,n_2\le Kn$ and $m\ge\rho n$ for
fixed $K,\rho$. To obtain the sequence of values of $n$ in \cref{thm:input},
let $r$ increase by a fixed even step large enough that the lower bound
on the next $n$ exceeds the upper bound on the previous one. Since $R$
increases by a fixed factor, the ratios of successive $n$ are bounded.


\begin{thebibliography}{99}

\bibitem{Abert10}
Mikl\'os Ab\'ert.
\newblock \emph{Some questions}.
\newblock 2 November 2010, Question~12.
\newblock \url{https://users.renyi.hu/~abert/questions.pdf}.

\bibitem{Abert18}
Mikl\'os Ab\'ert.
\newblock \emph{Sofic entropy and finite automata}.
\newblock Lecture abstract, ICMAT, 12, 13, and 15 March 2018.
\newblock
\url{https://www.icmat.es/rt/l2invariants2018/abstractabertadvanced.pdf}.

\bibitem{ATV}
Mikl\'os Ab\'ert, Andreas Thom, and B\'alint Vir\'ag.
\newblock \emph{Benjamini--Schramm convergence and pointwise convergence
of the spectral measure}.
\newblock Preprint, Theorem~4.
\newblock \url{https://users.renyi.hu/~abert/luckapprox.pdf}.

\bibitem{BOT02}
Andrej Bogdanov, Kenji Obata, and Luca Trevisan.
\newblock A lower bound for testing 3-colorability in bounded-degree graphs.
\newblock In \emph{Proceedings of FOCS 2002}, pages 93--102, 2002.
\newblock \url{https://lucatrevisan.github.io/pubs/bot.pdf}.

\bibitem{CRT05}
Bernard Chazelle, Ronitt Rubinfeld, and Luca Trevisan.
\newblock Approximating the minimum spanning tree weight in sublinear time.
\newblock \emph{SIAM Journal on Computing}, 34(6):1370--1379, 2005.
\newblock \url{https://doi.org/10.1137/S0097539702403244}.

\bibitem{Elek09}
G\'abor Elek.
\newblock \emph{Betti numbers are testable}.
\newblock arXiv:0907.5302, 2009.
\newblock \url{https://arxiv.org/abs/0907.5302}.

\bibitem{EP14}
Herbert Edelsbrunner and Salman Parsa.
\newblock On the computational complexity of Betti numbers:
reductions from matrix rank.
\newblock In \emph{Proceedings of SODA 2014}, pages 152--160, 2014.
\newblock
\url{https://pub.ista.ac.at/~edels/Papers/2014-J-01-BettiRank.pdf}.

\bibitem{LLHL26}
Yiming Li, Zimu Li, Zhengyi Han, and Zi-Wen Liu.
\newblock \emph{Parallelizable and addressable transversal non-Clifford
gates on good quantum LDPC codes}.
\newblock arXiv:2609.26691v3, 6 October 2026.
\newblock \url{https://arxiv.org/abs/2609.26691v3}.
\newblock See Definitions~2.1 and~2.5, Proposition~2.10,
Theorem~3.11, equations~(3.223)--(3.226), and Section~3.4.

\bibitem{Meszaros20}
Andr\'as M\'esz\'aros.
\newblock \emph{The distribution of sandpile groups of random regular graphs}.
\newblock arXiv:1806.03736v4, 28 January 2020.
\newblock \url{https://arxiv.org/abs/1806.03736v4}.
\newblock See the introduction following Theorem~1.9.

\bibitem{Meszaros21}
Andr\'as M\'esz\'aros.
\newblock \emph{Graph convergence, determinantal processes and the
sandpile group of random regular graphs}.
\newblock PhD thesis, Central European University, 2021.
\newblock \url{https://www.etd.ceu.edu/2021/meszaros_andras.pdf}.

\bibitem{Problem68}
Open Problems in Sublinear Algorithms.
\newblock \emph{Problem 68: Approximating Rank in the Bounded-Degree Model}.
\newblock Suggested by Yuichi Yoshida, Bertinoro 2014.
\newblock \url{https://sublinear.info/68}.

\bibitem{Yuster08}
Raphael Yuster.
\newblock Matrix sparsification for rank and determinant computations via
nested dissection.
\newblock In \emph{Proceedings of FOCS 2008}, pages 137--145, 2008.
\newblock \url{https://math.haifa.ac.il/raphy/papers/sparsifymat.pdf}.

\end{thebibliography}
\end{document}